\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Moving windows and intermittent observation of the free Schr\"odinger equation},pdfauthor={Christopher D. Long},pdfkeywords={Schrodinger equation, observability, intermittent damping, energy decay}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathcal N}
\newcommand{\Obs}{\mathcal O}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Moving windows and intermittent observation\\of the free Schr\"odinger equation}
\author{Christopher D. Long}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove an observation inequality for the free Schr\"odinger equation that is
uniform over all measurable time sets of measure $\mu$ in a fixed bounded
interval. On the standard torus in any dimension, every nonempty open
observation region works. On $\mathbb R^d$, a bounded nonnegative uniformly
continuous weight gives observability exactly when its average is bounded
below by a positive constant on every cube of some fixed side length.
For fixed geometry the squared observation cost is at most $\exp(C/\mu)$
as $\mu$ tends to zero. The proof moves a spatial window at the group
velocity of each Fourier mode and averages Jensen's inequality.
We also determine an optimal half-period observation schedule on the
Dirichlet interval. For waves on $\mathbb R^d$ with static bounded nonnegative damping
uniformly positive on a network of balls, we prove time integrability
of the energy for $H^2\times H^1$ data. The uniform energy bound of order
$(1+t)^{-1}$ is optimal at zero mass.
\end{abstract}
\par\normalsize

\section{Questions and scope}
Let $S(t)=e^{it\Delta}$ on the standard torus or on Euclidean space.
For $0<\mu\le T$ we seek a constant $c>0$ such that
\[
 \int_0^T\alpha(t)\int_{\Omega_t}|S(t)f(x)|^2\,dx\,dt
       \ge c\norm f_2^2
 \qquad\left(0\le\alpha\le1,\ \int_0^T\alpha(t)\,dt\ge\mu\right).
\]
Here $f$ is arbitrary in $L^2$. The constant may depend on the geometry,
$T$ and $\mu$, but must work for every such schedule $\alpha$.
The case $\alpha=\ind_E$ describes a detector switched on during $E$.
By squared observation cost we mean the reciprocal of the best common
$c$. Theorems \ref{tor} and \ref{eu} also allow the region to move, with
no speed constraint, under the uniform interior conditions stated there.
Time translation is harmless by unitarity.

Hante, Sigalotti and Tucsnak \cite[arXiv, Example 3.2, (34)]{HST} asked for a
uniform lower bound for observing a Dirichlet Schr\"odinger solution on a
subinterval during an arbitrary time set of prescribed measure. Corollary
\ref{dir} gives such a bound. An estimate for one prescribed measurable set can depend on its shape. Burq and Zhu
\cite[Theorem 1.2]{BZ} cover, in particular, the product of a fixed
measurable time set and an open box in every dimension, with more general
potentials. See also \cite[Theorem 1]{BZ2} for a resolvent criterion.
For quantitative bounds compare Miller \cite{Miller} on fast controls,
Tao \cite{Tao} for small balls on the two-torus and the iterated exponential
bound for boxes in \cite[Theorem 1.1]{LY}. We focus on the time dependence
for fixed geometry and allow measurable motion of the observing box.

Green and Kleinhenz \cite[p.~4, Questions 1 and 2]{GK} ask about observation
on $\R^d$ under relative density and about polynomial decay for waves.
Corollary \ref{uc} answers the first question for the stated bounded
uniformly continuous weights. Theorem \ref{wave} gives the wave conclusion
in the same class and for bounded measurable damping with a uniform network
of balls. Positive volume fraction alone in each large cube for an arbitrary
measurable spatial set is outside our argument. We treat the free Laplacian
throughout.

Relative density as a necessary condition and the one-dimensional
characterization have precedents in \cite{MP,HWW}. In dimension one,
Su, Sun and Yuan \cite{SSY} allow general thick measurable sets and
bounded continuous potentials for observation on intervals of time.
In higher dimensions compare T\"aufer \cite[arXiv, Theorem 2]{Tau} on periodic
open sets, Green and Kleinhenz \cite{GK} on the comb geometric control
condition and Le Balc'h and Yu \cite{DU} on thickness at shrinking scales.
The present sufficiency argument uses a fixed spatial scale in all dimensions,
without a periodicity hypothesis.

The starting point from the gradient stability papers \cite{LV,LVI} is to
remove the unitary motion and ask how much loss is visible on one block.
The new step is a lower bound for that block's observation form on \emph{all}
unit vectors. The geometry of the phase supplies this bound. Neither an
abstract comparison of losses nor diagonal estimates on single waves suffice.

\subsection{A logarithmic estimate}
For $K\ge1$ and $0<q\le1$ put
\[
 \Phi_K(q)=\frac q e K^{-1/q}.
\]
This is increasing in $q$. We will apply the following elementary inequality to ratios of squared amplitudes.
\begin{lem}\label{j}
On a probability space suppose $R\ge0$, $\int R\le K$,
$\int\log R\ge0$ and $0\le w\le1$ with $p=\int w>0$. Then
\[
 K^{-1}\int wR\ \ge\ p(1-p)^{(1-p)/p}K^{-1/p}\ \ge\ \Phi_K(p).
\]
The middle expression is interpreted by continuity at $p=1$.
\end{lem}
\begin{proof}
Apply concavity of the logarithm with the two densities $w/p$ and
$(1-w)/(1-p)$. Then
\[
 0\le p\log\frac{\int wR}{p}+(1-p)\log\frac K{1-p}.
\]
Rearrange and use $(1-p)\log(1-p)\ge-p$. For $p=1$ use Jensen directly.
\end{proof}

\section{The standard torus}
On $\T^d=(\R/2\pi\mathbb Z)^d$ write $dx,dy$ for normalized Haar measure.
On a period $[0,2\pi]$ write $d\nu=dt/(2\pi)$. Let $0\le\alpha\le1$,
$m=\int\alpha\,d\nu>0$. All space-time sets and weights below are measurable.
Let $b\ge0$ have integral one, $B=\int b^2<\infty$. Suppose that at almost
every active time (where $\alpha(t)>0$) there are centers $A_t$ of measure at least $\rho>0$ with
\[
 A_t+\operatorname{supp}b\subset\Omega_t.
\]
Inclusions may ignore null sets in each translated window. For example, if
$\Omega_t$ contains a measurably translated box, take $A_t$ to be its concentric
box of half the side lengths and $b$ the normalized indicator of the same
half box centered at zero. Then $\rho=B^{-1}$ is the normalized half-box volume.

\begin{thm}\label{tor}
For $u(t)=e^{it\Delta}f$ on $\T^d$,
\[
 \Obs=\int\alpha(t)\int_{\Omega_t}|u(t,x)|^2\,dx\,d\nu(t)
 \ \ge\ \Phi_B(\rho m)\norm{f}_2^2 .
\]
\end{thm}
\begin{proof}
Take a finite Fourier sum with coefficients $c_n$ and $\sum|c_n|^2=1$.
For $k\in\mathbb Z^d$ define
\begin{align}
 F(t,k,y)&=e^{i|k|^2t}\int u(t,x)e^{-ik\cdot x}b(x-y-2tk)\,dx \notag\\
 &=\sum_{\ell}c_{k+\ell}\widehat b(-\ell)e^{i\ell\cdot y}
                 e^{-i|\ell|^2t}. \label{window}
\end{align}
Our Fourier coefficient convention is
$\widehat b(n)=\int b(x)e^{-in\cdot x}\,dx$.
The shift cancels the linear term $2k\cdot\ell$. Thus $F$ is a polynomial
in $e^{-it}$ with constant coefficient $c_k$, for every $y$.
Set $w=\alpha(t)\ind_{A_t}(y+2tk)$. For fixed $t$, changing variables
$z=y+2tk$ \emph{before} summing over $k$ gives by Parseval
\begin{align}
 \sum_k\int |F|^2\,dy&=B,\notag\\
 \sum_k\int w |F|^2\,dy
 &=\alpha(t)\int |u(t,x)|^2\int_{A_t}|b(x-z)|^2\,dz\,dx
 \le B\alpha(t)\int_{\Omega_t}|u(t,x)|^2\,dx .\label{parse}
\end{align}
On the probability measure $|c_k|^2\,dy\,d\nu(t)$ summed over $c_k\ne0$,
take $R=|F/c_k|^2$. Jensen's formula in the disk gives a nonnegative
average of $\log R$ for every such $k,y$. Its positive part is integrable
by \eqref{parse}, so averaging is legitimate. We have $\int R\le B$,
$\int wR\le B\Obs$ and $\int w\ge\rho m$. Omitting the zero coefficients
only decreases the two upper bounds. Apply Lemma \ref{j} and pass to $L^2$
by unitarity and density.
\end{proof}

An arbitrary interval can be cut into $N$ pieces of length at most $2\pi$.
Select a piece carrying at least $1/N$ of the weight, translate its start to
zero and extend the weight by zero. No periodicity of the observation is needed.

\begin{cor}\label{dir}
Let $u$ solve the free Dirichlet problem on $(0,1)$ with initial value $f$.
For $0<a<b<1$, $\alpha:[0,T]\to[0,1]$ of integral $\mu>0$, put
$N=\lceil\pi T/2\rceil$ and $\rho=(b-a)/4$. Then
\[
 \int_0^T\alpha(t)\int_a^b |u(t,x)|^2\,dx\,dt
 \ \ge\ \frac4\pi\Phi_{1/\rho}\left(\frac{\rho\pi\mu}{2N}\right)\norm{f}_2^2 .
\]
\end{cor}
\begin{proof}
Extend $u(\tau/\pi^2,x/\pi)$ oddly to the circle. The norm is preserved,
while observation on $(\pi a,\pi b)$ has half the spatial mass of the original
observation. Normalized time is $d\tau/(2\pi)=(\pi/2)dt$. Split into $N$
pieces as above and use the half-interval window. Complex conjugation covers
the other sign convention for the evolution.
\end{proof}

\subsection{Which half-period schedule is best?}
The sentence following (34) in \cite{HST} suggests an interval extremum.
For clarity we optimize the \emph{lower} observation constant in (34) over
time sets. Our examples concern this spatially observed problem only. We do
not attribute the same statement to Seidman's scalar problem \cite{Sei}.

\begin{thm}\label{schedule}
Write $P=2/\pi$ and use the time coordinate $s=t/P$ in $[0,1]$.
For a spatial subinterval $\omega$ and a time set $E\subset[0,1]$, let
\[
 c_\omega(E)=\inf_{\norm f_2=1}P\int_E\int_\omega |u(Ps,x)|^2\,dx\,ds,
 \qquad d_n=\int_\omega 2\sin^2(n\pi x)\,dx.
\]
For every $\omega$ the set $E_*=[0,1/4]\cup[1/2,3/4]$ attains
\[
 \max_{|E|=1/2}c_\omega(E)=\frac P2\inf_{n\ge1}d_n.
\]
For $\omega=(1/24,1/4)$ every contiguous half period gives a strictly
smaller value. For $\omega=(1/4,3/4)$ every contiguous half period is
maximizing and some disconnected schedules give strictly smaller values.
\end{thm}
\begin{proof}
A normalized sine mode gives $c_\omega(E)\le P|E|d_n$ for every $n$.
For modes $n,j$ the time factor in the observation form is
$P\int_E e^{-2\pi i(n^2-j^2)s}\,ds$, since the eigenvalues are $n^2\pi^2$. For $E_*$ the Fourier coefficient at every
odd frequency vanishes by half-period repetition, and that at every nonzero
multiple of four vanishes by integration over one quarter. Every nonzero
difference $n^2-j^2$ is of one of these types. Thus the integrated observation
form is diagonal, first on finite sums and then by density.

For $\omega=(1/24,1/4)$,
\[
 d_n=|\omega|-\frac{\sin(n\pi/2)-\sin(n\pi/12)}{2n\pi}.
\]
The minimum occurs at $n=1$ since $1-\sin(\pi/12)>2/3$, the numerator
at $n=2$ is negative, and for $n\ge3$ the numerator divided by $n$ is at most
$2/3$. Modes 1 and 2 have positive spatial cross integral. Their frequency
difference is three, so their time cross integral on any half interval is
nonzero. A Hermitian two-by-two matrix with a nonzero off-diagonal entry
has least eigenvalue strictly below either diagonal entry.

For $\omega=(1/4,3/4)$ the even modes have $d_n=1/2$ and the odd ones have
$d_n=1/2+\sin(n\pi/2)/(n\pi)$, minimized at $n=3$. Opposite parities are
spatially orthogonal by reflection. Distinct modes of equal parity are
orthogonal in time on a half period, so the upper bound is attained there.
In contrast, take $E=\bigcup_{j=0}^7[j/8,j/8+1/16]$. Its coefficient at
frequency eight is nonzero and the spatial cross integral of normalized
modes 1 and 3 is $-1/\pi$. The same two-mode argument gives strict inequality.
\end{proof}

\section{Euclidean space}
Use Lebesgue measure in space and time, Fourier transform
$\widehat f(k)=\int f(x)e^{-ik\cdot x}\,dx$ and $d\kappa(k)=dk/(2\pi)^d$.
Let $J=[-T/2,T/2]$ and $\alpha$ have integral $\mu>0$ on $J$, with values in
$[0,1]$ and zero outside. Fix $b\ge0$ smooth of compact support with
$\int b=1$, $B=\int b^2$. At almost every active time require
\begin{equation}\label{thick}
 A_t+\operatorname{supp}b\subset\Omega_t,\qquad
 |A_t\cap Q|\ge\rho |Q|\quad\text{for every axis-parallel cube of side }L .
\end{equation}
Here $L>0$ and $0<\rho\le1$ are independent of $t$. For example, if every
cube of a fixed size contains a ball of a fixed positive radius in the region,
use concentric half balls as admissible centers and a window supported in a
smaller ball. More precisely, for a prescribed ball radius $r$ use
$\operatorname{supp} b\subset B(0,r/2)$ and take all centers $z$ with
$|B(z,r/2)\setminus\Omega_t|=0$. This is jointly measurable by integration,
contains half balls, and allows the inclusions in \eqref{thick} up to
null sets in each window. In general we assume jointly measurable centers.

\begin{lem}\label{poin}
For a set $A$ with the density in \eqref{thick} and $v\in H^1(\R^d)$,
\[
 \int_A|v|^2\ge \frac\rho2\norm{v}_2^2
       -(1+\rho/2) C_d L^2\norm{\nabla v}_2^2 .
\]
\end{lem}
\begin{proof}
Tile by cubes $Q$ of side $L$. For the mean $v_Q$,
$\rho|Q||v_Q|^2\le 2\int_{A\cap Q}|v|^2+2\int_Q|v-v_Q|^2$.
Use orthogonality of the mean and the cube Poincar\'e inequality and sum.
One may take $C_d=1/\pi^2$ since the first nonzero Neumann eigenvalue
on the cube is $\pi^2/L^2$ by separation of variables.
\end{proof}

Define for $j=0,1$
\[
 D_j(\tau)=\int |\ell|^{2j}|\widehat b(-\ell)|^2
                     e^{-2\tau|\ell|^2}\,d\kappa(\ell).
\]
Fix $\tau>0$ so large that $(1+\rho/2) C_d L^2 D_1\le\rho D_0/4$.
In fact one can take $\tau=(1+\rho/2)C_d L^2d/\rho$.
Indeed $D_0'=-2D_1$ and the heat kernel identity
\[
 D_0(\tau)=(8\pi\tau)^{-d/2}
 \iint b(x)b(z)e^{-|x-z|^2/(8\tau)}\,dx\,dz
\]
shows that $\tau^{d/2}D_0(\tau)$ is nondecreasing since $b\ge0$.
Thus $D_1/D_0\le d/(4\tau)$. Put $D=D_0(\tau)\in(0,B]$.

\begin{thm}\label{eu}
For $u=e^{it\Delta}f$ in $\R^d$ under \eqref{thick},
\[
 \Obs=\int_J\alpha(t)\int_{\Omega_t}|u(t,x)|^2\,dx\,dt
 \ \ge\ \pi\tau\Phi_{B/D}\left(\frac{\rho\mu\tau}
          {4\pi(\tau^2+T^2/4)}\right)\norm{f}_2^2 .
\]
\end{thm}
\begin{proof}
Start with a unit Schwartz function. Use the first line of \eqref{window}
with the Euclidean conventions. For real $t$ this equals
\[
 F(t,k,y)=\int\widehat f(k+\ell)\widehat b(-\ell)e^{i\ell\cdot y}
                         e^{-i|\ell|^2t}\,d\kappa(\ell).
\]
For each $k,y$ the latter integral extends continuously to the closed lower
half-plane and is bounded and holomorphic in its interior. Take
$h(k,y)=F(-i\tau,k,y)$. With $d\sigma=d\kappa(k)\,dy$, Plancherel first in
$y$ and then integration in $k$ yield
\[
 \int |h|^2\,d\sigma=D,\qquad
 \int |\nabla_y h|^2\,d\sigma=D_1(\tau).
\]
Indeed the inner integral of $|\widehat f(k+\ell)|^2$ over $k$ is one.
For each $k$ and active $t$ the translate $A_t-2tk$ has exactly the same
density guarantee. Applying Lemma \ref{poin} and integrating in $k$ yields
\begin{equation}\label{hweight}
 \int\ind_{A_t}(y+2tk)|h(k,y)|^2\,d\sigma\ge\rho D/4.
\end{equation}

Use the probability measure $D^{-1}|h|^2\,d\sigma\,P_\tau(t)\,dt$,
where $P_\tau(t)=\tau/[\pi(\tau^2+t^2)]$. Put $R=|F/h|^2$ on $h\ne0$,
and $w=\alpha(t)\ind_{A_t}(y+2tk)$. For fixed $k,y$ with $h\ne0$,
\[
 \int_\R P_\tau(t)\log R(t,k,y)\,dt\ge0 .
\]
Indeed use the map $\zeta\mapsto-i\tau(1+\zeta)/(1-\zeta)$,
which sends normalized boundary measure to $P_\tau(t)\,dt$.
Apply Jensen on interior circles to the analytic quotient and use reverse
Fatou for its log squared modulus, bounded above for each fixed $k,y$.
The possible exceptional boundary point at infinity has zero measure.
The Euclidean version of \eqref{parse}, with $\int d\kappa(k)$ in place of
the sum, gives the two moment bounds below. Indeed, for fixed real $t$,
put $z=y+2tk$ before integrating in $k$. Then
\[
 \int |F(t,k,z-2tk)|^2\,d\kappa(k)
   =\int |u(t,x)|^2|b(x-z)|^2\,dx.
\]
Integration in $z$ over all space gives $B$, and over $A_t$ gives at
most $B\int_{\Omega_t}|u(t,x)|^2dx$. Since $P_\tau\le1/(\pi\tau)$ and
omitting $h=0$ only decreases these upper bounds, we obtain
\[
 \int R\le B/D,\qquad
 \int wR\le B\Obs/(\pi\tau D)
\]
under our probability measure. In particular $\log^+ R\le R$ is integrable.
For each $k,y$ with $h\ne0$ the Poisson integral of $\log^- R$ is bounded
by that of $\log^+ R$. Integration against $|h|^2\,d\sigma/D$ and
Tonelli's theorem justify averaging the logarithmic inequality.
By \eqref{hweight}, $\int w\ge(\rho/4)\mu\inf_J P_\tau$.
Now $\Obs/(\pi\tau)\ge(D/B)\int wR$, so Lemma \ref{j} proves the
estimate. The observed space-time norm is at most $\sqrt T\norm f_2$,
which gives the extension by density.
\end{proof}

\paragraph{A second derivation of \eqref{hweight}.}
Let $b_t=e^{(\tau-it)\Delta}b$, so that
$\norm{b_t}_2^2=D$ and $\norm{\nabla b_t}_2^2=D_1$ for all real $t$.
In the moving-window identity replace $b$ by $b_t$.
The factor $e^{it|\ell|^2}$ in $\widehat b_t(-\ell)$ cancels the temporal
phase. For every fixed real $t$ this gives
\[
 h(k,z-2tk)=e^{it|k|^2}
       \int u(t,x)e^{-ik\cdot x} b_t(x-z)\,dx .
\]
Integrate its squared modulus first in $k$ and then over $z\in A_t$.
The result is $\int |u(t,x)|^2\int_{A_t}|b_t(x-z)|^2\,dz\,dx$.
For each $x$ the inner integral is at least $\rho D/4$ by Lemma \ref{poin}.
Only the real-time window $b$ in the estimate of $\int wR$ needs compact
support. Using $b_t$ there instead would introduce unobserved mass.

\begin{cor}\label{uc}
For bounded uniformly continuous $a:\R^d\to[0,1]$ the following are equivalent.
\begin{enumerate}
\item There are $L,\eta>0$ with $\int_Q a\ge\eta |Q|$ for every cube of side $L$.
\item For some $T>0$, $\int_0^T\norm{a e^{it\Delta}f}_2^2\,dt\ge c\norm f_2^2$
with $c>0$ for every $f$.
\item For every $T>0$ and every $0<\mu\le T$ the preceding bound holds with
a time weight $0\le\alpha\le1$ of integral at least $\mu$, uniformly in the weight.
\end{enumerate}
These remain equivalent if $a$ in the observation norm is replaced by $\sqrt a$.
\end{cor}
\begin{proof}
The set $A=\{a\ge\eta/2\}$ occupies at least fraction $\eta/2$ of each cube.
Uniform continuity supplies a fixed radius about every point of $A$ on which
$a\ge\eta/4$. Apply Theorem \ref{eu} with a window inside that radius and
$\Omega=\{a\ge\eta/4\}$, translating time by unitarity. This proves the third
assertion, which implies the second. If the first fails, choose cubes of side
$n$ with $\int_{Q_n}a\le1/n$. Translate a fixed unit Schwartz function to
their centers. Its free evolution has uniformly bounded supremum norm and
uniformly small $L^2$ tails outside those cubes as $n\to\infty$ on any fixed
compact time interval. Thus even the $\sqrt a$ observation tends to zero.
\end{proof}

\paragraph{Order of the cost.}
For fixed geometry and bounded $T$ the inverse lower bounds are at most
$\exp(C/\mu)$ as $\mu\downarrow0$. When a fixed observation region misses
a ball, a bound of this exponential order is necessary in the worst case.
Translate the time interval to $[0,T]$ by unitarity.
Take the active set $[0,\mu]$ and center a heat kernel in the missing ball at
$x_0$. Choose its complex time to be $z=\mu/2+i(t-\mu/2)$, which gives a free
solution. On the active interval $\operatorname{Re}(1/z)\ge1/\mu$.
The kernel $(4\pi z)^{-d/2}\exp(-|x-x_0|^2/(4z))$ has squared norm a constant
times $\mu^{-d/2}$ by Plancherel and exponentially small relative mass outside
the ball by Gaussian integration. On the torus periodize the kernel and multiply
by $(2\pi)^d$ for normalized Haar measure. Its constant coefficient is one.
On the observed region the sum is bounded by $C\mu^{-d/2}e^{-c/\mu}$, by
extracting half the Gaussian exponent using the missing radius and summing
the remainder over lattice translates. Normalization then proves the assertion
on either space. Compare Miller \cite{Miller}. This tests order in time only.
It leaves the worst small-time schedule and the best exponent constant undetermined.

\section{From observation to dissipation}
Let $S(t)$ be the free unitary group. Let $C(t)$ be a contraction such as
multiplication by $\sqrt{\alpha(t)}\ind_{\Omega_t}$ or $\sqrt{\alpha(t)}a$.
Assume strong measurability on each vector of the operators and adjoints on
separable Hilbert spaces. In the frame $y(t)=S(-t)u(t)$ put
$F(t)=S(-t)C(t)^*$. Linear damping by $C^*C$ becomes $y'=-FF^*y$. In
particular the positive operator
\[
 B_I=\int_I F(t)F(t)^*\,dt
\]
has exactly the free observation form as its quadratic form.
The integral here is taken on vectors. Norm measurability of a conjugated
multiplier is unnecessary.

\begin{thm}\label{damp}
Suppose on $I=[s,s+T]$ that $B_I\ge c_I I_{\rm id}$ with $c_I\ge0$, where $I_{\rm id}$ is
the identity. For $y'=-F(t)g(t,F(t)^*y)$ assume $g$ is measurable in time,
globally uniformly Lipschitz in the second argument, and
\[
 \operatorname{Re}\langle z,g(t,z)\rangle\ge m_0\norm z^2,\qquad
 \norm{g(t,z)}\le M\norm z,\qquad m_0>0.
\]
Then
\[
 \norm{y(s+T)}^2\le
 \left(1-\frac{2m_0c_I}{(1+MT)^2}\right)\norm{y(s)}^2.
\]
\end{thm}
\begin{proof}
The integral equation is well posed by Picard iteration on short intervals.
Write $r(t)=F(t)^*y(t)$. Integration gives
$\norm{y(t)-y(s)}\le M\sqrt T\norm r_{L^2(I)}$.
Hence $\sqrt{c_I}\norm{y(s)}\le\norm{F(\cdot)^*y(s)}_{L^2(I)}
\le(1+MT)\norm r_{L^2(I)}$. The squared norm drops by at least
$2m_0\norm r_{L^2(I)}^2$.
\end{proof}

The preceding observation bounds apply after any time translation. Thus,
under the same uniform spatial hypotheses, $\int_s^{s+T}\alpha\ge\mu>0$
for every $s\ge0$ gives uniform exponential stability. In particular this
applies to the localized Dirichlet damping in \cite{HST}. Conversely for
linear damping with $\norm{C(t)}^2\le\alpha(t)$, uniform exponential stability
over all starting times forces such a bound. Choose $T$ giving at least half
the initial squared norm lost on every block. The loss is at most
$2\norm{y(s)}^2\int_s^{s+T}\alpha$. This necessity concerns uniform stability.
For successive blocks $I_j$ covering the half-line, divergence of
$\sum_j c_{I_j}/(1+M|I_j|)^2$ still suffices for norm decay.

\paragraph{Connection to the sharp product bound.}
For linear damping partition any finite interval into steps of length at
most one. Let $P$ be the chronological product of $I_{\rm id}-B_{I_j}/2$
and $U$ the interaction evolution. The comparison in \cite[Theorem 1]{LVI}
yields, writing $\mathcal L(D)=I_{\rm id}-D^*D$,
\[
 K^{-1}\mathcal L(P)\le\mathcal L(U)\le K\mathcal L(P),
 \qquad K=2.093069\ldots .
\]
To apply that theorem take realifications and finite-rank orthogonal
projections $P_n\to I_{\rm id}$ strongly. The coefficients
$H_n=P_nFF^*P_n$ are norm measurable and contractive. Their integrated
steps converge strongly on each vector by dominated convergence. For the
evolutions on a fixed vector the error is bounded by
$\int_I\norm{(H_n-FF^*)y(t)}\,dt$ by contraction and variation of constants.
Both losses therefore converge as quadratic forms. On a single step the
observed mass controls the product loss since $B_I-B_I^2/4\ge3B_I/4$.
The proof of Theorem \ref{damp} is independent of the sharp comparison.
It is the uniform lower bound on $B_I$ that requires the moving windows.

\section{Polynomial wave energy decay}\label{wsec}

Anantharaman and L\'eautaud \cite[Theorem 2.3]{AL} obtained the implication
from Schr\"odinger observation to $t^{-1/2}$ decay of the energy norm in a
compact-resolvent setting. Wunsch \cite[arXiv, Theorem 1]{W} proved this rate for
positive mass under a periodic open lower bound on the damping. For a network
of balls and more general metrics compare the logarithmic rate of Burq and Joly
\cite[arXiv, Theorem 1.3]{BJ}. Joly and Royer \cite{JR} analyze the low-frequency
diffusion phenomenon in the asymptotically periodic case. Royer
\cite{Roy} obtains estimates uniform in the oscillation scale for periodic
Klein--Gordon damping. For related fractional equations see Green
\cite{Gr} in one dimension and Green, Jaye and Mitkovski \cite{GJM}
under geometric control. Inami and Suzuki \cite[arXiv, Theorem 1.7]{IS}
characterize logarithmic decay for positive-mass Klein--Gordon equations
in higher dimensions by thickness of a positive level set. That geometric
hypothesis permits sets containing no balls at all. Here we work with
the flat Laplacian, require no periodicity, and estimate the integral of the
energy directly. Zero is allowed in the continuous spectrum.

\begin{thm}\label{wave}
Let $A=-\Delta+m$ on $\R^d$, $m\ge0$, and $0\le a\le1$ measurable and
independent of time. Suppose there are $a_0,r,L>0$ such that every
axis-parallel cube of side $L$ contains a ball of radius $r$ on which
$a\ge a_0$ almost everywhere. This includes the relatively dense weights
of Corollary \ref{uc}, by enlarging the cubes. For
$u_{tt}+Au+a u_t=0$ with data $(u_0,v_0)\in H^2\times H^1$, put
\[
 E(t)=\norm{\nabla u(t)}_2^2+m\norm{u(t)}_2^2+\norm{u_t(t)}_2^2,\qquad
 \N^2=\norm{u_0}_{H^2}^2+\norm{v_0}_{H^1}^2 .
\]
Then, with a constant depending only on $d,m,a_0,r,L$,
\[
 \int_0^\infty E(t)\,dt+\sup_{t\ge0}(1+t)E(t)\le C\N^2 .
\]
In particular $t E(t)\to0$ for each fixed datum.
\end{thm}
\begin{proof}
Write $v=u_t$. Unmarked spatial norms below are $L^2$ norms. Bounded
perturbation of the wave group on $H^1\times L^2$ gives the strong solution
with $(u,v)\in C(H^2\times H^1)\cap C^1(H^1\times L^2)$ on finite time
intervals. Its energy satisfies $E'=-2\norm{\sqrt a\, v}^2$. The
time derivative is the energy solution with data $(v_0,-Au_0-av_0)$.
Approximation by strong solutions gives the integrated energy identity
also for that datum. Thus
\begin{equation}\label{both}
 \sup_{t\ge0}\big(E(t)+\norm{v_t(t)}^2+\norm{A^{1/2}v(t)}^2\big)
 +\int_0^\infty\big(\norm{\sqrt a\,v}^2+\norm{\sqrt a\,v_t}^2\big)dt
 \le C\N^2.
\end{equation}
No spatial derivative of $a$ occurs.

\paragraph{A uniform stationary estimate.}
Observation for $e^{-itA}$ with multiplier $\sqrt a$ on $[0,1]$ follows
from Theorem \ref{eu} on the level region $\{a\ge a_0\}$, since the mass
contributes only a phase. For $w\in H^2$ and real $s$ the difference
between $e^{-itA}w$ and $e^{-its^2}w$ has norm at most
$t\norm{(A-s^2)w}$ on that interval by Duhamel's formula. Consequently
\begin{equation}\label{helm}
 \norm w^2\le C\big(\norm{(A-s^2)w}^2+\norm{\sqrt a\,w}^2\big).
\end{equation}
The constant is uniform down to $s=0$. This is the necessary direction
of the classical resolvent criterion for observability, for which see
Miller \cite{MR}.

\paragraph{Integrating the kinetic energy.}
For $R>2$ let $\chi_R$ be a smooth function supported in $(0,R+1)$
equal to one on $[1,R]$, between zero and one, with uniformly bounded first
and second derivatives supported in the two unit end intervals.
For example take $\chi_R(t)=\theta(t)\theta(R+1-t)$ where $\theta$ is
smooth, vanishes for $t\le 1/4$ and equals one for $t\ge 3/4$, with
$0\le\theta\le1$. Extend
$V=\chi_R v$ by zero to negative times. In distributions,
\[
 (\partial_t^2+A)V=G_R,\qquad
 G_R=-\chi_R a v_t+2\chi_R'v_t+\chi_R''v .
\]
By \eqref{both} and $a^2\le a$,
$\int_{\R}(\norm{G_R}^2+\norm{\sqrt a\,V}^2)\,dt\le C\N^2$ uniformly in $R$.
Taking the time Fourier transform gives
$(A-s^2)\widehat V(s)=\widehat G_R(s)$.
To check the domain, both transforms have values in $L^2_x$. Testing
against smooth spatial test functions gives the equality in distributions
in space for each $s$ by compact time support. Hence
$A\widehat V(s)=\widehat G_R(s)+s^2\widehat V(s)\in L^2_x$ and
$\widehat V(s)\in H^2_x$ by the spatial Fourier transform. This avoids
assuming $v(t)\in H^2$. Apply \eqref{helm} and Plancherel in time to obtain
\[
 \int_1^R\norm{v(t)}^2\,dt
 \le \int_{\R}\norm V^2\,dt
 \le C\int_{\R}\big(\norm{G_R}^2+\norm{\sqrt a\,V}^2\big)\,dt\le C\N^2.
\]
Use \eqref{both} on $[0,1]$ and let $R\to\infty$.

\paragraph{Potential energy without a mass gap.}
The balls give positive volume fraction for the level set, so
Lemma \ref{poin} yields, with $C_0$ fixed,
\[
 \norm u^2\le C_0\big(\norm{A^{1/2}u}^2+\norm{\sqrt a\,u}^2\big).
\]
The key endpoint term is the displacement paired with the velocity.
Define $J(t)=\operatorname{Re}\langle v,u\rangle+\norm{\sqrt a\,u}^2/2$.
Differentiation using the equation gives
$J'=\norm v^2-\norm{A^{1/2}u}^2$. Using
$\norm v\norm u\le C_0\norm v^2+\norm u^2/(4C_0)$ gives
\[
 J(t)\ge -C_0\norm v^2-\frac14\norm{A^{1/2}u}^2
                   +\frac14\norm{\sqrt a\,u}^2\ge -C\N^2 .
\]
In particular there is no need to bound $\norm u$ by homogeneous energy.
Since $|J(0)|\le C\N^2$, integration to arbitrary $R$ gives
$\int_0^R\norm{A^{1/2}u}^2dt\le C\N^2$. This proves integrability of $E$.
Monotonicity gives $tE(t)\le2\int_{t/2}^t E(s)\,ds$, proving both remaining
statements.
\end{proof}

\paragraph{Sharpness at zero mass.}
No estimate $E(t)\le o(t^{-1})\N^2$ uniform over the data holds even for
$a=1$, $m=0$. For each large $T$, take $\norm{u_0}_2=1$ with Fourier support
in $T^{-1}\le|\xi|^2\le2T^{-1}$, and set
$\widehat v_0=\lambda(\xi)\widehat u_0$, where
$\lambda=(-1+\sqrt{1-4|\xi|^2})/2$ on this shell. Then $\N$ is bounded
independently of $T$. The exact solution is
$\widehat u(t,\xi)=e^{t\lambda(\xi)}\widehat u_0(\xi)$ there.
Since $-2|\xi|^2\le\lambda\le-|\xi|^2$, we get
$E(T)\ge e^{-8}/T$. The data here vary with $T$. This is consistent with
the strictly faster decay for each fixed datum.
\paragraph{Limits and verification status.}
For $m=0$ the estimate concerns homogeneous energy. No uniform decay of
$\norm{u(t)}_2$ is asserted. The estimate uses one extra derivative.
The arguments do not address arbitrary rough thick sets in higher dimensions,
general potentials or an optimal spatial cost. The arguments and text
were primarily generated by ChatGPT under the contributor's direction.
Checks included separate derivations and numerical tests using Python,
NumPy and SciPy. The arguments do not depend on numerical evidence.
The \href{https://github.com/long-mathematics/aging-oscillators}{project repository}
contains the tests and a record of the comparisons with prior work.
This paper is the seventh in the series and can be read independently.
No formal verification or external peer review is claimed.

\end{document}